\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\mathcal V}
\newcommand{\Law}{\mathcal L}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Var}{Var}

\title[Injective homoclinic codings]{Injective homoclinic codings for algebraic group actions}
\author{Sihan Chen}
\hypersetup{pdftitle={Injective homoclinic codings for algebraic group actions},pdfauthor={Sihan Chen}}

\begin{document}

\begin{abstract}
We prove Hayes's conjecture on the almost-everywhere injectivity of the
specified homoclinic coding for semi-lopsided principal algebraic actions.
This includes the case of a square-summable formal inverse with centered
digits. We also answer Li and Liu's question on positively column-lopsided
matrices by proving that almost every input has a singleton fiber in the
full digit space, under their original hypotheses on the digit law.
The general result concerns integral group-ring matrices with an acyclic
dependency graph and an absolute coefficient comparison matrix of spectral
radius at most one. At spectral radius one, a square-summable formal
inverse and independent uniform digits give a measurable isomorphism with
Haar measure, with centered odd alphabets in the square-summable setting
and arbitrary consecutive alphabets when the inverse is summable.
\end{abstract}

\maketitle

\noindent\textit{Note on related work.}
Time constraints limited the scope and depth of the literature search.
Readers who identify substantial overlap with their own publicly
available manuscripts are invited to contact the author at
\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}.

\section{Introduction}

An integral group-ring matrix gives an algebraic action on the kernel
of a torus convolution. A formal inverse of the matrix can define a
coding of this action from a Bernoulli shift. Two questions are whether
the coding carries the given digit law to Haar measure and whether its
input can be recovered from its output. Both concern the specified
convolution map.

Lind and Schmidt studied explicit Bernoulli codings for free-group
actions and proposed a scalar lopsided conjecture
\cite[Conjecture~8.1]{LindSchmidt}. Hayes constructed the Haar factor
map for semi-lopsided scalar elements under two formal inverse
hypotheses and conjectured that the map is injective modulo null sets
\cite[Corollary~5.2 and Conjecture~1]{Hayes}. His weak equivalence
theorem for formal square-summable matrix inverses gives a separate
relation to Bernoulli shifts \cite[Theorem~1.1]{HayesWeak}.
Li and Liu proved singleton fibers for positively row-lopsided
matrices, allowing dependence between digits at the same group site.
Their result includes the strictly lopsided scalar cases. They also
proved the Haar pushforward for row- and column-lopsided matrices with
the uniform product digit law and asked for the corresponding
singleton-fiber theorem in the column-lopsided case
\cite[Theorem~1.1, Corollary~1.2 and Proposition~5.1]{LiLiu}.
The symbolic representations of Li and Schmidt
\cite[Theorem~3.18]{LiSchmidt} use a symbolic space constructed for
intrinsically ergodic principal actions of amenable groups.

\subsection{Setting and statements}

Let \(\Gamma\) be a countable group with identity \(e\), and let
\(q\geq 1\). Put \([q]=\{1,\ldots,q\}\) and \(\V=\Gamma\times[q]\).
For a matrix \(A=\sum_{s\in\Gamma} A_s s\in M_q(\Z\Gamma)\) use column
notation for the right-shift operator
\begin{equation}\label{eq:convolution}
  (T_A u)_{v,i}=\sum_{j,s}(A_s)_{ij}u_{vs,j}.
\end{equation}
The same formula acts on \(\T^\V\), where \(\T=\R/\Z\).
Write \(X_A=\ker(T_A:\T^\V\to\T^\V)\) and let \(m_{X_A}\) be its
normalized Haar measure. The group acts by the left shift
\((g\cdot u)_{v,i}=u_{g^{-1}v,i}\).
Throughout the paper the matrices have the form
\begin{equation}\label{eq:matrix}
  A=M-F,\qquad
  M=\operatorname{diag}(m_1,\ldots,m_q),\qquad
  F_{ij}=\sum_s a_{ij,s}s,\qquad m_i\in\Z_{\geq1}.
\end{equation}
Define \(C_{ij}=\sum_s|a_{ij,s}|\) and \(B=M^{-1}C\). The
dependency graph on \(\V\) has an arrow \((v,i)\to(vs,j)\) for every
nonzero \(a_{ij,s}\). Our acyclicity hypothesis means that there is
no nonempty directed closed walk in this graph. When it holds, we
write \(w\preceq z\) if \(z\) is reachable from \(w\), including
the length-zero path, and \(w^\uparrow=\{z:w\preceq z\}\).
A set is \emph{forward closed} if it contains \(w^\uparrow\) for
each of its vertices \(w\).

For each \(i\), let \(I_i\) be an interval of \(m_i\) consecutive
integers and let \(Y=(\prod_i I_i)^\Gamma\).
A real formal inverse \(H\) of \(A\) satisfies \(AH=HA=I_q\)
as coefficient identities. Each product is defined because \(A\)
has finite support. For a summable inverse, the homoclinic coding
\(\Phi_A:Y\to X_A\) is \(d\mapsto\pi T_Hd\), where \(\pi\)
is reduction modulo one in every coordinate. For a square-summable
inverse and product centered digits, the real convolution is
defined in coordinatewise \(L^2\). Section~\ref{sec:inverse}
gives the construction and shows that the equivariant coding
is well defined on an invariant conull set.

\begin{theorem}[Product digit coding]\label{thm:main}
Suppose that the dependency graph of \(A\) is acyclic, that
\(\rho(B)\leq1\), and that \(A\) has a square-summable formal
inverse. Give all vertices independent uniform digits. If the
inverse is only assumed square summable, assume that all \(m_i\)
are odd and take
\[
  I_i=\left\{-\frac{m_i-1}{2},\ldots,\frac{m_i-1}{2}\right\}.
\]
If the inverse is summable, use any intervals of \(m_i\)
consecutive integers. Then \(\Phi_A\) is a measure-preserving
isomorphism from the product digit shift onto \((X_A,m_{X_A})\).
\end{theorem}

\begin{theorem}[Singleton fibers in the strict case]\label{thm:strict}
Suppose that the dependency graph is acyclic and \(\rho(B)<1\).
Then \(A\) has a summable inverse. Give \(Y\) the product over
group sites of a law on \(\prod_i I_i\) with uniform coordinate
marginals. Assume either that the digits at a site are independent
or that no nonempty directed path returns to its starting group
site, even at a different type. For almost every \(d\in Y\),
\[
   \Phi_A^{-1}\bigl(\Phi_A(d)\bigr)=\{d\}
   \quad\text{in the entire space }Y.
\]
In particular the coding is a measurable conjugacy with
its pushforward measure.
For the uniform product digit law, \(\Phi_A\) gives an almost
topological conjugacy onto \(X_A\) with Haar measure.
\end{theorem}

Here an almost topological conjugacy is a measure-preserving
equivariant homeomorphism between invariant dense \(G_\delta\)
sets of full measure. The two stated results allow different
notions of injectivity. Theorem~\ref{thm:main} recovers the digits
on a conull set. Theorem~\ref{thm:strict} also rules out
exceptional preimages of a typical coded point.

\begin{corollary}[Hayes's conjecture]\label{cor:hayes}
Let \(f=m e-\sum_{s\in S} a_s s\in\Z\Gamma\), where \(m\geq1\),
\(m\geq\sum_s |a_s|\), and the semigroup generated by \(S\) using
nonempty words omits \(e\). Suppose either that \(m\) is odd
and \(f\) has a square-summable formal inverse, or that \(f\)
has a summable formal inverse. In the first case use the
uniform law on the centered \(m\)-digit alphabet. In the
second case one may take the uniform law on \(\{1,\ldots,m\}\).
The homoclinic coding in Hayes's Conjecture~1 is an
isomorphism onto \((X_f,m_{X_f})\).
\end{corollary}

\begin{corollary}[The column-lopsided question]\label{cor:column}
Li and Liu's Theorem~1.1 holds for positively column-lopsided
matrices with its original digit-law hypothesis. For independent
uniform digits the corresponding almost topological conjugacy
with Haar measure holds as well.
\end{corollary}

\subsection{Proof outline}

For the strict theorem we bound the positive and negative
integer differences possible in a fiber by looking at each
forward cone. Integer differences also appear in Li and Liu's
proof for row-lopsided matrices \cite[\S4]{LiLiu}.
Averaging the rounded inequalities for the extrema
over the digit at the cone's base gives a vector inequality
\(b\leq Bb\). In the critical case we use the same first-moment
inequality for two inputs sampled conditionally on the same
output. The conditional Haar law on a forward-closed set
justifies averaging the base digit in that pair. At spectral radius
one, equality in the first-moment inequality orders the signed
differences of the successor lifts. Conditional quantiles then
give two linear equations. A comparison of their square-summable
solutions forces the conditional quantiles to be constant.
The proof proceeds first on irreducible type blocks and then
recovers the blocks successively.

\section{Formal inverses and their support}\label{sec:inverse}

Coefficients of a square-summable column are indexed by
\((g,i)\in\V\). If \(L_s b\) denotes left translation
\((L_s b)(g)=b(s^{-1}g)\) on coefficient functions, then
left multiplication by \(A\) on a column \(b\) is the operator
with coordinates \((Ab)_i(g)=\sum_{j,s}(A_s)_{ij}b_j(s^{-1}g)\).
In particular it is bounded on \(\ell^2(\V)\).
Let \(F_+\) be formed from \(F\) by replacing every \(a_{ij,s}\)
by \(|a_{ij,s}|\), and put \(A_+=M-F_+\).
The identities below use finite convolution whenever one factor
has finite support.

\begin{lemma}\label{lem:analytic}
Suppose the dependency graph is acyclic and \(\rho(B)\leq1\).
Left multiplication by \(A\) on \(\ell^2(\V)\) is injective
with dense range. A one-sided square-summable formal inverse
is two-sided. If \(H\) is such an inverse, its entry at
\((i,j,g)\) can be nonzero only when \((e,i)\preceq(g,j)\).

Suppose additionally that \(B\) is irreducible. If a
square-summable column \(h^+_{\cdot j}\) solves
\(A_+h^+_{\cdot j}=e_j\delta_e\), where \(e_j\) is the \(j\)-th
coordinate vector, then
\begin{equation}\label{eq:comparison}
   |H_{ij,g}|\leq h^+_{ij,g}\qquad(i\in[q],\ g\in\Gamma).
\end{equation}
The support and column statements also hold for a single type
with no arrows.
\end{lemma}

\begin{proof}
First take an irreducible block and write \(\rho=\rho(B)\).
The case \(q=1\) with \(F=0\) has \(H=m_1^{-1}e\) and is
immediate. Otherwise \(\rho>0\). Choose positive right and
left Perron vectors \(r,l\) with \(Br=\rho r\) and
\(l^{\mathsf T}B=\rho l^{\mathsf T}\). Put \(p_i=l_ir_i\)
and \(Q=M^{-1}F\), \(Q_+=M^{-1}F_+\).
For a coefficient column \(b\) define \(x_i=b_i/r_i\).
The weights in the \(i\)-th row of \(Qb/r_i\) have absolute
values \(\lambda_{ij,s}=m_i^{-1}|a_{ij,s}|r_j/r_i\).
They sum to \(\rho\), and
\(\sum_{i,s}p_i\lambda_{ij,s}=\rho p_j\).
Using the Hilbert-space inequality for a weighted average of
the signed translates \(L_s x_j\) gives
\begin{equation}\label{eq:contraction}
  \sum_i p_i\|(Qb)_i/r_i\|_2^2
  \leq \rho \sum_{i,j,s}p_i\lambda_{ij,s}\|x_j\|_2^2
  =\rho^2\sum_i p_i\|x_i\|_2^2 .
\end{equation}
The same bound holds for \(Q_+\).

For \(\rho<1\) both operators are strict contractions in
this weighted norm. For \(\rho=1\), if \(Qb=b\), equality in
\eqref{eq:contraction} gives \(x_i=\sgn(a_{ij,s}) L_s x_j\)
along every type edge with label \(s\). Each type in this
block lies on a directed type cycle. If its labels multiply
to \(g\), any finite order of \(g\) would produce a directed
closed walk in \(\V\) by iterating the cycle. Thus \(g\) has
infinite order, and composition along the cycle gives
\(x_i=\pm L_g x_i\). The absolute values of the coefficients
would be constant on each infinite orbit of \(\langle g\rangle\),
so square summability gives \(x_i=0\). The same argument
applies to \(Q_+\) with positive signs. For a contraction
the fixed spaces of the operator and its Hilbert-space
adjoint coincide. Indeed, when one fixes \(x\), the inner
product of the other applied to \(x\) with \(x\) is
\(\|x\|^2\), and equality in Cauchy--Schwarz gives the
claim. Therefore \(I-Q\) and \(I-Q_+\) have trivial kernels
and dense ranges. The same conclusions hold for \(A\) and
\(A_+\), using the invertible diagonal matrix \(M\) and
equivalence of the weighted norm to the original norm.

For \(0<t<1\), the resolvent of \(Q\) exists in the weighted
norm and \(\|(1-t)(I-tQ)^{-1}\|\leq1\). The resolvent
identity gives \((1-t)(I-tQ)^{-1}\to0\) strongly, first on
\((I-Q)\ell^2(\V)\) and then on its closure. Indeed for
\(u=(I-Q)v\),
\((I-tQ)^{-1}u=v-(1-t)(I-tQ)^{-1}Qv\) is bounded in
norm as \(t\uparrow1\). Consequently, if \(Ah=e_j\delta_e\),
then
\begin{equation}\label{eq:abel}
  h=\lim_{t\uparrow1}(I-tQ)^{-1}M^{-1}e_j\delta_e
  \quad\text{in }\ell^2(\V).
\end{equation}
The \(n\)-th power in the resolvent series contributes
only along paths of length \(n\) in the dependency graph.
Coefficientwise convergence in \eqref{eq:abel} proves
the support assertion on the block. The analogous
resolvent for \(Q_+\) has nonnegative coefficients and
dominates the absolute coefficients term by term. Applying
\eqref{eq:abel} to both column equations gives
\eqref{eq:comparison}.

For general \(B\), order the strongly connected components
of its type graph so that an edge between components
points from a smaller to a larger index. A strongly
connected component is a maximal set of types mutually
reachable by directed paths. Then \(A\) is block upper
triangular and each diagonal block has the properties
just established, including the trivial single-type case.
The equations \(Ab=0\) can be solved from the last block
upward, giving zero in every block. The standard Hilbert
adjoint of \(A\) is block lower triangular with injective
diagonal blocks, by dense range for each diagonal block.
It is therefore injective by forward substitution, so \(A\)
has dense range.

If \(AH=I_q\), then \(A(HA-I_q)=0\), and injectivity
on square-summable columns gives \(HA=I_q\). If \(HA=I_q\)
first, take the group-ring adjoint. Left multiplication by
\(A^*\) on the coefficient Hilbert space is the Hilbert
adjoint just considered. Applying the previous argument
to \(A^*H^*=I_q\) gives the reverse identity as well.

It remains to verify the support for the full matrix.
The equations \(AH=I_q\) and injectivity of the diagonal
blocks give zero for every block \(H_{rs}\) with \(r>s\),
by backward substitution within each column block.
Each \(H_{rr}\) is the formal inverse of \(A_{rr}\).
For a fixed column block \(s\), the entries for \(r<s\)
satisfy
\[
    A_{rr}H_{rs}=\sum_{k>r}F_{rk}H_{ks}.
\]
The right-hand side uses only finite convolutions and is
square summable. Apply \eqref{eq:abel} column by column.
Formula \eqref{eq:abel} holds with an arbitrary
square-summable right-hand side in place of \(e_j\delta_e\),
by the same resolvent identity. Consider a coordinate
\((g,i)\) of this column, whose source index is in block
\(s\). The coefficient of the right-hand side at \((g,i)\)
is supported on labels of paths beginning at type \(i\)
that first cross to a larger type block and end at the
source type. This follows by downward induction in \(r\).
Powers of \(Q_{rr}\) in the resolvent prepend paths within
block \(r\). Thus every approximant has the required
support, and the square-summable limit preserves it.
\end{proof}

In passing from a formal inverse to a random field, let \(D\)
have independent uniform coordinates on the prescribed
alphabets. Write \(\mu_i=\E D_{e,i}\) and
\(\sigma_i^2=\Var(D_{e,i})\). Take \(c_0=0\) for
centered digits. In the summable case, take
\(c_0=(\sum_s H_s)\mu\), regarded as a constant field.
Then \(T_Ac_0=\mu\), by the augmentation of \(AH=I_q\)
in the summable case and directly in the centered case.
The formula
\begin{equation}\label{eq:lift}
  U_{v,i}=c_{0,i}+\sum_{j,s}H_{ij,s}(D_{vs,j}-\mu_j)
\end{equation}
converges in \(L^2\) at every coordinate by orthogonality.
Choose a version at each \((e,i)\) and translate it to
all group sites. The support statement in Lemma~\ref{lem:analytic}
allows these versions to be measurable in their respective
forward cones. Finite convolution commutes with
coordinatewise \(L^2\) convergence. Thus \(T_AU=D\)
almost surely at all vertices, by the formal identity
\(AH=I_q\), and \(X=\pi U\) belongs to \(X_A\).
The variance of this real lift is
\begin{equation}\label{eq:source-variance}
  \E(U_{e,i}-c_{0,i})^2=\sum_j\sigma_j^2\|H_{ij}\|_2^2.
\end{equation}
For summable \(H\), \eqref{eq:lift} agrees with the ordinary
continuous coding on all of \(Y\).

\section{Full fibers in the strict case}\label{sec:strict}

\begin{proof}[Proof of the singleton-fiber assertion of Theorem~\ref{thm:strict}]
If \(\rho(B)<1\), the matrix Neumann series
\[
       H=\sum_{n\geq0}(M^{-1}F)^n M^{-1}
\]
converges entrywise in \(\ell^1\). Indeed the matrix
of the entrywise \(\ell^1\) norms of the \(n\)-th term is
bounded by \(B^nM^{-1}\). The series is an inverse and
each of its entries has the path support described above.

For \(d,d'\in Y\) with \(\Phi_A(d)=\Phi_A(d')\), the
array \(u=T_H(d'-d)\) is integral and satisfies
\(d'=d+T_Au\). Choose an integer \(K\) larger than
\(\|T_H(d'-d)\|_\infty\) for every pair in \(Y\), using the
summability of \(H\) and the bounded digit intervals.
On \(w^\uparrow\) consider every array \(u\) of integers
in \([-K,K]\) for which \(d+T_Au\) has the prescribed
digits throughout that cone. All equations on the cone
use only vertices in the cone. Define \(p_w(d)\) to
be the largest feasible value of \(u_w\) and \(n_w(d)\)
the largest feasible value of \(-u_w\).
The zero array is feasible. The set of feasible pairs
of digits and arrays on the cone is compact, since each
local condition is closed in the product of finite
alphabets. Projections of its intersections with the
coordinate inequalities for \(u_w\) are compact too.
Thus \(p_w,n_w\) are measurable functions of the digits
on the cone. Restriction of a feasible array to any
successor's cone is feasible there.

Write \(w=(v,i)\), \(\ell_i=\min I_i\), and
\(z=\sum_{j,s}a_{ij,s}u_{vs,j}\). The condition at \(w\)
is equivalent to the integer equation
\begin{equation}\label{eq:strict-round}
    u_w=\left\lceil\frac{z-(d_w-\ell_i)}{m_i}\right\rceil .
\end{equation}
Let \(Z_+\) bound \(z\) from above by using
\(|a_{ij,s}|p_{vs,j}\) for positive coefficients and
\(|a_{ij,s}|n_{vs,j}\) for negative coefficients in the
sum. Let \(Z_-\) bound \(-z\) from above by interchanging
\(p\) and \(n\) in that sum. Both depend only on the
digits at the strict successors of \(w\). Under either
digit hypothesis in the theorem, \(d_w-\ell_i\) is
uniform on \(\{0,\ldots,m_i-1\}\) given all these digits.
For independent coordinates this follows from acyclicity.
Otherwise all the strict successors are at group sites
different from that of \(w\). For any integer \(z_0\),
\[
   \frac1{m_i}\sum_{h=0}^{m_i-1}
      \left\lceil\frac{z_0-h}{m_i}\right\rceil
      =\frac{z_0}{m_i},
\]
as is seen by writing \(z_0=m_i k+r\) with \(0\leq r<m_i\).
Apply this identity to the upper bound for \(p_w\) in
\eqref{eq:strict-round} with \(z=Z_+\), and to the upper
bound for \(n_w\) with \(z=-Z_-\) and a reversed sign.
By stationarity the vector \(b_i=\E(p_{e,i}+n_{e,i})\)
satisfies
\[
             0\leq b\leq Bb .
\]
Since \(B^n\to0\), the vector is zero. On a conull subset
of \(Y\), both bounds vanish at every vertex by countability.
Every collision array is feasible on every forward cone,
so it must vanish at all vertices. The finite convolution
equation \(d'=d+T_Au\) then gives \(d'=d\).
\end{proof}

\section{Conditional Haar measure}\label{sec:conditional}

In this section and Section~\ref{sec:critical}, assume the hypotheses
of Theorem~\ref{thm:main} for an irreducible type block, allowing the
single type with no arrows. Use the random variables \(D,U,X\)
from \eqref{eq:lift}. For a forward-closed subset \(J\) let
\(K_J=\{x\in X_A:x|_J=0\}\).

\begin{lemma}[Conditioning on forward-closed sets]\label{lem:conditional}
For a fixed forward-closed set \(J\), the restriction \(X_J\)
is measurable with respect to \(D_J\). Given \(D_J\), the
law of \(X\) is Haar measure on the coset of \(K_J\) determined
by \(X_J\). In particular \(X\) is Haar distributed and
\begin{equation}\label{eq:conditional-independence}
       \Law(D_J\mid X)=\Law(D_J\mid X_J)
       \quad\text{almost surely}.
\end{equation}
\end{lemma}

\begin{proof}
The first assertion follows from the support of \(H\).
We use a Fourier argument based on the denominator criterion
in Hayes's proof of the Haar pushforward
\cite[Corollary~5.2]{Hayes} and its matrix version in
\cite[\S5]{LiLiu}.
For \(\alpha\in\Z^{(\V)}\) write
\(\chi_\alpha(x)=\exp(2\pi\mathrm{i}\sum_w\alpha_w x_w)\)
for the corresponding character restricted to \(X_A\).
Let \(b=T_H^*\alpha\), defined as a finite linear combination
of the rows of the kernel of \(H\). Thus
\(b_{g,j}=\sum_{v,i}\alpha_{v,i}H_{ij,v^{-1}g}\) is square
summable, and \(T_A^*b=\alpha\) by \(HA=I_q\).
These adjoint formulas are coefficient identities on finite
test arrays. The random phase of \(\chi_\alpha(X)\) is
\[
       \sum_w \alpha_w c_{0,\tau(w)}
       +\sum_z b_z(D_z-\mu_{\tau(z)})\pmod{1},
\]
where \(\tau(v,i)=i\) and the sum is taken in \(L^2\).

Put \(E=\V\setminus J\), which is predecessor closed.
If \(b_E\) is integral, it is finitely supported. Extend it
by zero on \(J\). The character associated to
\(\alpha-T_A^*b_E\) is supported on \(J\) and agrees with
\(\chi_\alpha\) on \(X_A\). Indeed the adjoint calculation at
each vertex in \(E\) uses only its predecessors, and
\(T_A^*b_E\) vanishes as a character on \(\ker T_A\).
Thus the character has a fixed value on the specified coset.

If \(b_E\) has a nonintegral entry, write
\(\eta_z=b_z-n_z\in[-1/2,1/2)\) for \(z\in E\), with
\(n_z\in\Z\). The array \(\eta\), extended by zero on \(J\),
vanishes at infinity. Let \(r_z=(T_A^*\eta)_z\) for \(z\in E\).
Because \(E\) is predecessor closed and \(T_A^*b=\alpha\),
this residual is integral. The finite support of \(A\)
implies \(r\) vanishes at infinity, so \(r\) has finite support.

There exists a vector \(h>0\) with \(M^{-1}C^{\mathsf T}h\leq h\).
For an irreducible block take \(h=M^{-1}l\), where
\(l^{\mathsf T}B=\rho(B)l^{\mathsf T}\). For the type with
no arrows any positive \(h\) works.
At a vertex \(z=(g,i)\in E\) with \(r_z=0\) and
\(\eta_z\neq0\), the adjoint equation implies
\[
  \frac{|\eta_z|}{h_i}
   \leq \sum_{k,s}
      \frac{|a_{ki,s}|h_k}{m_i h_i}
      \frac{|\eta_{gs^{-1},k}|}{h_k}.
\]
The coefficients sum to at most one. Thus some predecessor
has weighted magnitude at least \(|\eta_z|/h_i>0\).
Repeat the argument until reaching a vertex where the
residual is nonzero. An infinite continuation would consist
of distinct vertices by acyclicity and would contradict
vanishing at infinity. Starting at a nonzero entry of
\(\eta\) shows that the residual support is nonempty.

Choose a minimal vertex \(w\) of this finite residual support
in the reachability order. Every immediate predecessor of \(w\)
has zero fractional part. Any nonzero fractional part there
would produce a nonzero residual at a strict ancestor of \(w\)
by the preceding argument. Consequently
\[
      m_{\tau(w)}\eta_w=r_w\in\Z\setminus\{0\},\qquad
      b_w\in m_{\tau(w)}^{-1}\Z\setminus\Z .
\]
The factor \(\E[\exp(2\pi\mathrm{i} b_w D_w)]\) vanishes
because \(D_w\) is uniform on \(m_{\tau(w)}\) consecutive
integers. The coordinate \(D_w\) is independent of all
the other digits, and \(w\in E\). Isolating this term
in the phase shows \(\E[\chi_\alpha(X)\mid D_J]=0\).
Also \(x^0=\pi T_H\delta_w\) lies in \(X_A\) by \(AH=I_q\),
where \(\delta_w\) is the unit array at \(w\). The path
support of \(H\) gives \(x^0|_J=0\), since no vertex in \(J\)
can reach \(w\). The character has
\(\chi_\alpha(x^0)=\exp(2\pi\mathrm{i} b_w)\neq1\), so its
integral over Haar measure on the coset of \(K_J\) vanishes
as well.

These two cases give the conditional Fourier coefficients
for every finite-support character. The characters determine
probability measures on \(X_A\) and there are countably many
of them. This proves the claimed conditional law. Taking
\(J=\varnothing\) proves the Haar assertion.
For general \(J\), the conditional distribution of \(X\)
given \(D_J\) depends on \(D_J\) through \(X_J\) alone.
Since \(X_J\) is a function of both \(D_J\) and \(X\), this
is conditional independence of \(D_J\) and \(X\) given \(X_J\).
For instance, for bounded measurable \(a(D_J)\) and \(b(X)\),
successive conditioning gives
\[
  \E[a(D_J)b(X)\mid X_J]
    =\E[a(D_J)\mid X_J]\E[b(X)\mid X_J].
\]
This proves \eqref{eq:conditional-independence}.
\end{proof}

For each \(w\) define the forward-closed set
\begin{equation}\label{eq:jw}
      J_w=\V\setminus\{z:z\preceq w\}.
\end{equation}
It contains all immediate successors of \(w\) and their cones.
We use Lemma~\ref{lem:conditional} for the empty set and the
countable families \(w^\uparrow,J_w\). Its almost-sure conclusions
can therefore be imposed simultaneously for these sets.
Given \(D_{J_w}\), all the corresponding successor lifts are
determined. With \(w=(v,i)\), the equation \(T_AU=D\) shows
that \(X_w\) is uniform on the \(m_i\) distinct roots of
\begin{equation}\label{eq:roots}
    m_i x_w=\sum_{j,s}a_{ij,s}X_{vs,j}\quad\text{in }\T,
\end{equation}
since each of the \(m_i\) possible digits for \(D_w\) gives
a different root. The set of roots is a function of
\(X_{J_w}\), so the root law is the same given \(X_{J_w}\).

\section{Digit recovery on an irreducible block}\label{sec:critical}

\subsection{The first-moment inequality}

Sample \(X\) with its Haar law and take two conditionally
independent digit arrays \(D,D'\) from the conditional law
of \(D\) given \(X\). Regular conditional laws exist on
these countable products of standard Borel spaces. Each
array, paired with \(X\), has the original coding law.
The joint law of \((D,D',X)\) is shift invariant by
equivariance of the coding and uniqueness of conditional
laws. Write \(U,U'\) for their lifts and
\(c_w=U'_w-U_w\in\Z\). The coordinates of \(c\) are
integrable by square summability of the lifts.

Fix \(w=(v,i)\). By \eqref{eq:conditional-independence}, the
conditional distribution of the two restrictions \(D_{J_w}\)
and \(D'_{J_w}\), given \(X\), is the product of two
copies of the law of \(D_{J_w}\) given \(X_{J_w}\).
It follows that the pair of restrictions is independent of
\(X_w\) conditionally on \(X_{J_w}\). Furthermore \(X_{J_w}\)
is determined by \(D_{J_w}\). Hence the law of \(X_w\)
given both digit restrictions is the uniform root law
\eqref{eq:roots}. For fixed first-array successor lifts,
these roots are in bijection with \(D_w\). In particular,
\(D_w\) is uniform on \(I_i\) given both restrictions.

Given these restrictions, set
\(s_w=m_i^{-1}\sum_{j,s}a_{ij,s}c_{vs,j}\), which is
determined by them. The condition
\(D'_w=D_w+m_ic_w-\sum_{j,s}a_{ij,s}c_{vs,j}\in I_i\)
gives the same rounding formula as in
\eqref{eq:strict-round}. If \(m_is_w=m_i k+r\) with
\(0\leq r<m_i\), the value of \(c_w\) is \(k+1\)
on the \(r\) smallest digits for \(D_w\) and \(k\)
on the others. The conditional mean is \(s_w\).
The function \(x\mapsto |x|\) is affine between adjacent
integers, so the conditional mean of \(|c_w|\) is
\(|s_w|\). It follows that
\[
 \E|c_{v,i}|
  =\frac1{m_i}\E\left|\sum_{j,s}a_{ij,s}c_{vs,j}\right|
  \leq\frac1{m_i}\sum_{j,s}|a_{ij,s}|\E|c_{vs,j}|.
\]
In terms of \(b_i=\E|c_{e,i}|\), stationarity gives
\begin{equation}\label{eq:first-moment}
                      0\leq b\leq Bb .
\end{equation}
For \(\rho(B)<1\), \eqref{eq:first-moment} gives \(b=0\).
The two lifts then agree, so the conditional law of the lift
given \(X\) is a point mass almost surely.

Suppose \(\rho(B)=1\). Pairing \eqref{eq:first-moment}
with a strictly positive left Perron vector gives equality
in every row. The defect in the triangle inequality is
nonnegative, so for every parent \(w\) the variables
\begin{equation}\label{eq:one-sign}
              a_{ij,s}(U'_{vs,j}-U_{vs,j})
              \qquad\bigl((j,s)\text{ with }a_{ij,s}\ne0\bigr)
\end{equation}
have a common weak sign almost surely. This holds at once
for all parents by countability and stationarity.

\subsection{Conditional quantiles}

For \(0<t<1\) let \(u_w(t,x)\) be the conditional quantile
of \(U_w\) given \(X=x\), defined by the generalized inverse
of the conditional distribution function. These quantiles
are jointly measurable in \(t,x\). They can be chosen
equivariantly in \(w,x\), by choosing base-site versions and
translating them. Equation \eqref{eq:conditional-independence}
for \(w^\uparrow\) shows that their dependence on \(x\) is
through \(x|_{w^\uparrow}\). Here \(U_w\) is a function
of \(D|_{w^\uparrow}\).
For almost every \(x\), the conditional distribution of \(U_w\)
is supported on the closed discrete set of real lifts of \(x_w\).

For almost every fixed \(x\) and any parent \(w=(v,i)\),
the joint conditional law of the signed child variables
\(a_{ij,s}U_{vs,j}\) is represented by their quantiles at
one common uniform parameter. To see this, take any two
of these variables, \(Y_1,Y_2\), and their events
\(\{Y_1\leq b_1\},\{Y_2\leq b_2\}\) for rational
thresholds. If neither event were contained in the
other up to null sets, independent draws from the two
opposite differences would give opposite signs for the
coordinate differences, contradicting \eqref{eq:one-sign}.
Thus the events are nested up to null sets. Intersecting a
finite family of such events has probability equal to the
smallest of their probabilities. This identifies the joint
distribution with the common-quantile representation, first
on rational lower rectangles and then on all Borel sets.
This is the usual comonotone representation
\cite[Theorem~2.1]{PuccettiWang}, here applied to the
conditional law.

Use \(t_{ij,s}=t\) for \(a_{ij,s}>0\) and \(t_{ij,s}=1-t\)
for \(a_{ij,s}<0\). The function
\(t\mapsto a_{ij,s}u_{vs,j}(t_{ij,s},x)\) is nondecreasing
and has the appropriate signed marginal when the parameter
is uniform. Hence the collection of these functions gives
the joint conditional law above. For fixed \(x_w\), put
\(\widetilde x_w\in[-1/2,1/2)\) for its representative.
The lift at the parent is uniquely determined by the child
sum \(z=\sum_{j,s}a_{ij,s}U_{vs,j}\) and the constraint
that its digit lie in \(I_i\). It is
\[
  \widetilde x_w+
     \left\lceil\frac{\ell_i+z-m_i\widetilde x_w}{m_i}\right\rceil .
\]
For admissible child lifts, \(z-m_i\widetilde x_w\) is
integral by \(x\in X_A\). The displayed function is
nondecreasing in \(z\). Applying it to the child sum from
the joint quantile representation gives a nondecreasing
representation of the parent's conditional distribution.
It agrees almost everywhere in \(t\) with \(u_w(t,x)\).
In particular the array
\begin{equation}\label{eq:quantile-digit}
  d_w(t,x)=m_i u_w(t,x)
    -\sum_{j,s}a_{ij,s}u_{vs,j}(t_{ij,s},x)
\end{equation}
takes values in \(I_i\) for almost every \((t,x)\), at all
vertices simultaneously.

We next check the joint statistics of the two arrays
\(d(t,X)\) and \(d(1-t,X)\). By Fubini's theorem and
countability, for almost every fixed \(t\) all the
preceding digit and lift identities hold almost surely
for \(t\) and \(1-t\).
For such a \(t\) and fixed \(w\), every successor quantile
in \eqref{eq:quantile-digit} is a function of \(X_{J_w}\).
With these lifts fixed, the roots in \eqref{eq:roots}
are in bijection with the \(m_i\) digits that satisfy
\eqref{eq:quantile-digit}. The parent quantile has the
prescribed fractional part \(X_w\).
The root law given \(X_{J_w}\) therefore makes both
\(d_w(t,X)\) and \(d_w(1-t,X)\) uniform on \(I_i\)
conditionally on \(X_{J_w}\).

For any finite set of distinct vertices, select one of the
two parameters at each vertex. Choose a minimal vertex
\(w\) of the set. All the other selected digits are
measurable with respect to \(X_{J_w}\), because a vertex
\(z\neq w\) in the set cannot be an ancestor of \(w\)
and \(z^\uparrow\subset J_w\). The selected digit at \(w\)
is uniform given this information. Removing \(w\) and
iterating proves that the selected digits have the product
of the uniform laws. In particular any pair of digits
at distinct vertices, with either parameter chosen
independently at each, is independent.

\subsection{The second-moment inequality}

Fix \(0<t<1/2\) for which the previous conclusions hold
and the quantile fields at \(t\) and \(1-t\) have
square-integrable coordinates. The latter is valid for
almost every \(t\) by integration of the conditional laws
and \eqref{eq:source-variance}. Suppressing \(X\) in
the notation, form the stationary fields
\begin{align*}
 V_w &=\tfrac12(u_w(t)+u_w(1-t))-c_{0,\tau(w)},&
 W_w &=\tfrac12(u_w(1-t)-u_w(t)),\\
 P_w &=\tfrac12(d_w(t)+d_w(1-t))-\mu_{\tau(w)},&
 R_w &=\tfrac12(d_w(1-t)-d_w(t)).
\end{align*}
Here \(W_w\geq0\). Adding and subtracting the two
identities \eqref{eq:quantile-digit} gives
\begin{equation}\label{eq:two-linear-equations}
                     T_A V=P,\qquad T_{A_+}W=R.
\end{equation}
In the difference equation, a negative edge coefficient
interchanges the two child quantiles, so the resulting
matrix uses the absolute value of that coefficient.
The subtraction of \(c_0\) in the sum equation uses
\(T_A c_0=\mu\).

Both \(P\) and \(R\) are centered, and each of these
fields is uncorrelated across distinct vertices, by the
previous independence assertion. Let
\(\tau_{P,j}^2=\E P_{e,j}^2\) and
\(\tau_{R,j}^2=\E R_{e,j}^2\). The sum-of-squares
identity for the half sum and half difference gives
\begin{equation}\label{eq:variance-split}
          \tau_{P,j}^2+\tau_{R,j}^2=\sigma_j^2 .
\end{equation}
There is no independence requirement for \(P\) and \(R\)
at the same vertex.

We compute lower bounds on the second moments by orthogonal
projection. For a type \(j\) with \(\tau_{P,j}^2>0\), define
\[
   \beta_{ij}(g)=\frac{\E[V_{e,i}P_{g,j}]}{\tau_{P,j}^2}.
\]
Bessel's inequality gives \(\beta_{\cdot j}\in\ell^2(\V)\).
By stationarity,
\[
      \E[V_{s,k}P_{g,j}]=\E[V_{e,k}P_{s^{-1}g,j}].
\]
Consequently the coefficient identity
\[
   (A\beta_{\cdot j})_i(g)
      =\frac{\E[(T_A V)_{e,i}P_{g,j}]}{\tau_{P,j}^2}
      =\delta_{ij}\delta_{e,g}
\]
follows from \eqref{eq:two-linear-equations} and the
orthogonality of the \(P\) coordinates. By
Lemma~\ref{lem:analytic} this solution is \(H_{\cdot j}\).
Likewise, for any \(j\) with \(\tau_{R,j}^2>0\), the
correlations of \(W\) with \(R_{g,j}\) give a
square-summable solution \(h^+_{\cdot j}\) to
\(A_+h^+_{\cdot j}=e_j\delta_e\).
By \eqref{eq:comparison} its coefficients dominate the
absolute values of those of \(H_{\cdot j}\).

The families used for each projection are orthogonal across
both group coordinates and source types. In the projection
for \(W\) one may include the constants, orthogonal to
the centered \(R\) variables. Dropping types of zero
variance in the corresponding projections, we obtain
\begin{align}
 \E(V_{e,i}^2+W_{e,i}^2)
   &\geq \sum_j(\tau_{P,j}^2+\tau_{R,j}^2)
                  \|H_{ij}\|_2^2+(\E W_{e,i})^2 \notag\\
   &=\E(U_{e,i}-c_{0,i})^2+(\E W_{e,i})^2 .
   \label{eq:second-moment}
\end{align}
The last equality uses \eqref{eq:variance-split} and
\eqref{eq:source-variance}.
On the other hand, \(V_{e,i}^2+W_{e,i}^2\) is the mean of
\((u_{e,i}(t)-c_{0,i})^2\) and
\((u_{e,i}(1-t)-c_{0,i})^2\).
Integrating its expectation against \(2\,dt\) on
\((0,1/2)\) gives exactly
\(\E(U_{e,i}-c_{0,i})^2\), since the conditional quantile
at a uniform parameter samples the conditional law.
Inequality \eqref{eq:second-moment} then implies
\(\E W_{e,i}=0\) for almost every \(t\) in this interval.
Since \(W_{e,i}\geq0\), the two quantiles coincide for
almost every \((t,x)\).

A nondecreasing quantile that agrees with its reflection
almost everywhere is constant almost everywhere. Indeed,
if its law gives positive mass to two separated intervals,
then for a set of small positive parameters its lower
quantile is in or below the first interval and its
reflected quantile is in or above the second. Therefore
the conditional law of \(U_w\) given \(X\) is a point
mass almost surely, at all \(w\) at once. The conditional
expectations of the lift coordinates give a measurable
recovery map. Applying \(T_A\) to the recovered lift
recovers \(D\). The recovery and coding maps can be
restricted to invariant conull Borel sets, by equivariance
and countability of \(\Gamma\). Together with Lemma~\ref{lem:conditional}
this proves the measure-preserving isomorphism for the
irreducible block.

\section{Successive recovery of the type blocks}\label{sec:blocks}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Order the type blocks as in Lemma~\ref{lem:analytic}.
The inverse \(H\) is block upper triangular and \(H_{rr}\)
is the inverse of \(A_{rr}\). The diagonal inverse has the
summability required by the digit law for that block.
For each \(r\) let \(X^{(r)}\) be the torus kernel of the
matrix on blocks with indices at least \(r\).
The projection \(X^{(r)}\to X^{(r+1)}\) is surjective.
Indeed, given the higher coordinates, the equation in
block \(r\) can be solved because \(T_{A_{rr}}\) is
surjective on the full torus for that block. To see the
latter fact, its dual on finite-support integral arrays
is injective by the formal right inverse
\(A_{rr}H_{rr}=I\). Explicitly,
\(T_{A_{rr}}^*\alpha=0\) for a finite test array \(\alpha\)
implies \(T_{H_{rr}}^*T_{A_{rr}}^*\alpha=\alpha=0\).
This adjoint identity uses finite tests as in
Lemma~\ref{lem:conditional}.

The kernel of \(X^{(r)}\to X^{(r+1)}\) identifies
with \(X_{A_{rr}}\) and each fiber is a coset of that
kernel. For a surjective homomorphism of compact groups,
Haar measure disintegrates over Haar measure on the
quotient with translated Haar measure on the fibers.
This follows by averaging any continuous test function
over the kernel. The average descends to the quotient,
and its integral there equals the Haar integral of the
original function.

Writing \(D_r\) for the digit array in block \(r\), the
output in that block is
\begin{equation}\label{eq:tail-coding}
    X_r=\Phi_{A_{rr}}(D_r)+\pi\sum_{s>r}T_{H_{rs}}D_s .
\end{equation}
The terms are well defined in the centered \(L^2\)
sense or by absolute summation, as in \eqref{eq:lift}.
In the last block this is just the diagonal coding,
so its digits are recovered and its output has Haar law
by the irreducible-block result. Suppose the digits of the
blocks above index \(r\) have already been recovered from
\(X_{>r}\) and that this tail has Haar law on \(X^{(r+1)}\).
Conditionally on \(D_{>r}\), the second term in
\eqref{eq:tail-coding} is fixed. The first term has
Haar law on \(X_{A_{rr}}\) by independence of the digits
and the diagonal theorem. Since \(X^{(r)}\) obeys the
torus equations almost surely, this conditional law on
block \(r\) is the translated Haar measure of the
appropriate fiber. Because \(D_{>r}\) is already
determined by \(X_{>r}\), it is also that law
conditionally on \(X_{>r}\). The disintegration formula
now gives Haar law on \(X^{(r)}\). Subtracting the
known torus translation in \eqref{eq:tail-coding}
and using the diagonal inverse recovers \(D_r\).
Induction proves the theorem for all type blocks.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:strict}]
The continuous map \(\Phi_A\) on the full digit space
is onto by Theorem~\ref{thm:main} with the uniform
product law, since its image
is compact and Haar measure has full support.
Equip \(Y\) with a compatible metric. For each
\(n\geq1\), the set of \(x\in X_A\) with two preimages
at distance at least \(1/n\) is compact. It is the
projection of a closed set in \(X_A\times Y\times Y\).
Thus the set \(X_{\mathrm{one}}\) of singleton fibers is
an invariant \(G_\delta\). Its preimage has full
measure for each law in the strict theorem, so
\(X_{\mathrm{one}}\) has full pushforward measure.
The inverse of the restriction to these sets is
continuous, since any convergent output sequence
with singleton limiting fiber has all cluster points
of its preimages in that same fiber. Compactness of
\(Y\) then gives convergence of the preimages.
In the uniform product case both sets are dense
by full support, and the pushforward is Haar by
Theorem~\ref{thm:main}.
\end{proof}

\section{The two questions and a matrix example}

\begin{proof}[Proof of Corollary~\ref{cor:hayes}]
For \(q=1\), the comparison matrix consists of the
single entry \(m^{-1}\sum_s|a_s|\). A directed closed
walk is precisely a nonempty word in the support
directions that equals \(e\). The positive cone of
the left-invariant partial order in Hayes's conjecture
therefore gives the acyclicity hypothesis. Conversely
the semigroup of nonempty words defines such an order
by adjoining \(e\) and using the reachability relation.
Hayes's one-sided formal inverse convention agrees with
ours by Lemma~\ref{lem:analytic}. With the right-shift
convention \eqref{eq:convolution}, the map in that
conjecture is convolution by the inverse followed by
reduction modulo one. Its two digit laws are the
centered \(m\)-digit law for a square-summable inverse
with odd \(m\) and the uniform law on \(\{1,\ldots,m\}\)
for a summable inverse. Theorem~\ref{thm:main} applies
in both cases.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:column}]
In the notation of \cite[Definitions~3.1 and 3.4]{LiLiu},
write the matrix as \(f=\operatorname{diag}(M_i s_i)-g\)
and let \(u=\operatorname{diag}(\sgn(M_i)s_i)\).
The matrix \(A=f u^{-1}\) has diagonal term
\(M=\operatorname{diag}(|M_i|)\) and remaining matrix
\(F=g u^{-1}\). The digit space is unchanged and
the torus coordinate change \(T_u\) conjugates the
two codings, since \(A^{-1}=u f^{-1}\). This is also the
normalization in \cite[Lemma~4.2]{LiLiu}. In particular
it does not mix the input coordinates at different sites.

The column-lopsided hypothesis is
\(\sum_k\|F_{ki}\|_1<m_i\) for every \(i\), where \(m_i=|M_i|\).
Thus \(CM^{-1}\) has column sums less than one. It is
similar to \(B=M^{-1}C\), so \(\rho(B)<1\).
Positivity in \cite[Definition~3.4]{LiLiu} places
the support of \(F\) in a common subsemigroup of \(\Gamma\)
omitting \(e\). A nonempty dependency path therefore
cannot return to its starting group site, at any type.
Theorem~\ref{thm:strict} applies with their original
site law and its uniform marginals. The product law
gives their almost topological conclusion for Haar measure.
\end{proof}

\begin{example}[A nonprincipal critical action]\label{ex:critical}
Let \(\Gamma\) be freely generated by \(a,b,c,d\) and take
\[
   F=\begin{pmatrix}0&a+b+c\\ a+b+d&0\end{pmatrix},
   \qquad A=3I_2-F .
\]
The dependency graph is acyclic because every nonempty
path is labeled by a positive word of positive length.
Here \(B=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
has spectral radius one. Set \(Q=F/3\). In each row of
\(Q^n\), exactly one entry has support, and this entry
has \(3^n\) distinct words of length \(n\), each with
coefficient \(3^{-n}\). The type sequence is determined
by the initial type and the length, so distinct choices
of letters at the successive steps give distinct words.
Supports for different \(n\) are disjoint by word
length. Consequently \(H=\frac13\sum_{n\geq0}Q^n\)
is square summable. The partial sums satisfy both
inverse identities up to the remainder \(Q^{n+1}\),
which tends to zero in the square-summable norm.
Hence \(H\) is a formal inverse. The augmentation of
\(A\) is
\(3\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)\),
which is singular. Augmentation is a homomorphism on
the summable group algebra, so a summable inverse is
impossible.

The dual module of this action is noncyclic.
Indeed \(\widehat X_A\) is the cokernel of right
multiplication by \(A\) on the finite-support rows over
\(\Z\Gamma\), by \eqref{eq:convolution} and Pontryagin
duality. Regard \(\mathbb F_3\) as a right
\(\Z\Gamma\)-module by augmentation modulo \(3\).
Tensoring the presentation with \(\mathbb F_3\) gives
the cokernel of the zero endomorphism of
\(\mathbb F_3^2\), since all entries of the augmentation
of \(A\) vanish modulo \(3\). The result has dimension
two. A cyclic module has tensor dimension at most one,
by right exactness applied to its one-generator
presentation. Thus \(X_A\) is not algebraically
conjugate to a scalar principal action.
Theorem~\ref{thm:main} gives its specified nine-symbol
Bernoulli coding.

For a presentation of the same action whose labels
have no common positive semigroup, take
\(u=\operatorname{diag}(e,a^2)\) and \(A'=u A u^{-1}\).
An edge label \(s\) from type \(i\) to type \(j\)
becomes \(u_i s u_j^{-1}\). Relabeling vertices by
\((v,i)\mapsto(vu_i,i)\) preserves the dependency graph
up to isomorphism. The new labels include \(a^{-1}\)
and \(a^3\). A semigroup containing both also contains
\(e\). Conjugating both \(A\) and \(H\) by \(u\)
preserves the inverse identities and square
summability, so the theorem applies directly to
this presentation as well.
\end{example}

\section*{AI use disclosure}

OpenAI's Codex was used to develop parts of the mathematical
argument, audit the proofs and references, and draft and
revise the manuscript.

\end{document}